\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\input{glyphtounicode}
\hypersetup{
  pdftitle={Unions of congruent stadiums and a question of Kiss and Vidny\'anszky},
  pdfauthor={August Norman},
  pdfsubject={An answer to Question 4.8 of arXiv:1402.5452},
  pdfkeywords={perimeter-to-area ratio, Keleti's perimeter area conjecture, Cheeger set, stadium}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\DeclareMathOperator{\conv}{conv}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\R}{\mathbb R}
\newcommand{\auditor}{OpenAI's GPT-6.3 Astra}
\title{Unions of congruent stadiums and a question of Kiss and Vidny\'anszky}
\author{August Norman}
\date{29 December 2026; revised 2 January 2027}
\begin{document}
\begin{abstract}
Kiss and Vidny\'anszky asked whether there is a compact convex set in the plane, other than a disc, whose perimeter-to-area ratio is the largest among all finite unions of sets congruent to it. We show that every stadium, that is, every set of points within distance $1$ of a given segment of positive length, has this property. The proof combines an induction that was posted on MathOverflow in 2010 for unit squares, where its hypothesis fails, with the known fact that a stadium is its own Cheeger set. The proof and the text were generated by an AI model.
\end{abstract}
\maketitle

\section{Introduction}

Keleti proved that the perimeter-to-area ratio of a finite union of congruent compact convex sets is bounded \cite{Keleti}, and asked whether for unit squares the best bound is $4$, the ratio of a single square. Kiss and Vidny\'anszky \cite{KV} showed that it is not. For discs, a single disc does have the largest ratio, by a result of Gyenes \cite{Gyenes}. Kiss and Vidny\'anszky noted that no other convex example was known, and asked the following. Here $p$ is perimeter and $a$ is area.

\begin{quote}
\textbf{Question 4.8 of \cite{KV}.} Does there exist a compact convex set $C$ apart from a disc, so that $p(C)/a(C)$ maximises the perimeter-to-area ratio among the finite unions of sets congruent to $C$?
\end{quote}

\begin{theorem}\label{main}
Yes. For every $L>0$, the \emph{stadium}
\[ C=\{x\in\R^2:\ x\text{ is within distance }1\text{ of a fixed segment of length }L\} \]
has this property.
\end{theorem}

\subsection*{What was known}
The two ingredients of the proof are not new. The induction in Section~\ref{sec:proof} is given for unit squares in a 2010 answer by user1688 on MathOverflow \cite{MO}. There it reduces Keleti's question to the statement that every subset of the unit square has perimeter at least $4$ times its area. That statement is false, as one sees by cutting off a corner. The corresponding statement for the stadium is Lemma~\ref{lem:cheeger}. It is a special case of a theorem of Kawohl and Lachand-Robert \cite[Theorem~2]{KL}, who name the stadium as an example of a convex set that is its own Cheeger set. We include a proof of Lemma~\ref{lem:cheeger} only to keep this note self-contained. What appears to be new is putting the two together to answer Question~4.8. We found no earlier answer in the literature.

\subsection*{Conventions}
We write $\abs E$ for the area of $E$ and $P(E)$ for its perimeter in the sense of De Giorgi, which does not change when $E$ is changed by a set of zero area. A \emph{body} is a compact convex set with nonempty interior. We put
\[ \lambda=\frac{P(C)}{\abs C}=\frac{2L+2\pi}{2L+\pi},\qquad\text{so } 1<\lambda<2 . \]
The following lemma shows that for the sets considered here it makes no difference whether perimeter is understood as $P$ or as the length of the boundary.

\begin{lemma}\label{lem:boundary}
If $U$ is a finite union of bodies, then $P(U)$ is the length of the topological boundary $\partial U$.
\end{lemma}
\begin{proof}
By Federer's theorem \cite[Chapter~16]{Maggi}, $P(U)$ is the length of the set of points at which $U$ has density neither $0$ nor $1$. This set lies in $\partial U$. So it is enough to show that all but countably many $x\in\partial U$ belong to it.

Let $x\in\partial U$. Then $x$ lies on the boundary of at least one of the bodies and in the interior of none, and it has positive distance from the bodies that do not contain it. We leave out the countably many corners of the bodies, so that each body containing $x$ has a tangent line at $x$.
\begin{itemize}
\item If two of these bodies have non-parallel tangent lines at $x$, then $x$ is an isolated point of the intersection of their boundaries. There are only countably many such $x$.
\item If two of them have opposite outer normals at $x$, then they lie on opposite sides of a line and meet in a segment or a point of it. If $x$ is an interior point of that segment, then each of the two bodies contains a half-disc around $x$ on its own side of the line, so $x$ is an interior point of $U$, which is false. So $x$ is an endpoint of the segment, or the single common point. There are finitely many such $x$.
\item Otherwise all bodies containing $x$ have the same outer normal at $x$, and $U$ has density $1/2$ at $x$. \qedhere
\end{itemize}
\end{proof}

\section{Subsets of the stadium}

\begin{lemma}\label{lem:cheeger}
If $S$ is a finite union of bodies contained in $C$, then $P(S)\ge\lambda\abs S$.
\end{lemma}
\begin{proof}
\emph{Step 1: $S$ is convex.} Then $S$ is a body, so it has positive area. Let $r$ be its inradius. Since $S\subseteq C$, we have $r\le1$. Bonnesen's inequality at the inradius \cite{Osserman} says
\begin{equation}\label{bonnesen}
\abs S\le rP(S)-\pi r^2 .
\end{equation}
If $P(S)\ge2\pi$, then the right-hand side of \eqref{bonnesen} is increasing in $r$ on $[0,1]$, so $\abs S\le P(S)-\pi$. Since $\abs S\le\abs C$, we get
\[ \frac{P(S)}{\abs S}\ge1+\frac{\pi}{\abs S}\ge1+\frac{\pi}{\abs C}=\lambda . \]
If $P(S)<2\pi$, then the isoperimetric inequality gives $\abs S\le P(S)^2/(4\pi)<P(S)/2$, so $P(S)/\abs S>2>\lambda$.

\emph{Step 2: $S$ is connected.} Let $T=\conv S$. Then $T$ is a body contained in $C$, and $\abs S\le\abs T$. Every line that meets $T$ also meets $S$, because $S$ is connected. Almost every such line meets $\partial S$ in at least two points: the exceptions are supporting lines of one of the finitely many bodies that make up $S$, and the supporting lines of a body have measure zero. So the Cauchy--Crofton formula \cite{Santalo} gives $P(S)\ge P(T)$. By Step 1,
\[ P(S)\ge P(T)\ge\lambda\abs T\ge\lambda\abs S . \]

\emph{Step 3: the general case.} The set $S$ has finitely many connected components, and each of them is a finite union of bodies. Areas and boundary lengths add up over the components, so the inequality for $S$ follows from Step 2.
\end{proof}

\section{Proof of the theorem}\label{sec:proof}

For every measurable set $E$ of finite area and finite perimeter put $D(E)=\lambda\abs E-P(E)$. This number does not change when $E$ is changed by a set of zero area, and it is $0$ if $E$ has zero area. We show by induction on $n$ that $D(U)\ge0$ for every union $U$ of $n$ sets congruent to $C$. For $n=1$ we have $D(U)=0$.

Let $n\ge2$ and $U=A\cup B$, where $A$ is a union of $n-1$ sets congruent to $C$ and $B$ is one such set. We have
\[ \abs{A\cup B}+\abs{A\cap B}=\abs A+\abs B,\qquad P(A\cup B)+P(A\cap B)\le P(A)+P(B) ; \]
for the second relation see \cite[Chapter~12]{Maggi}. Hence
\begin{equation}\label{D}
D(A\cup B)\ge D(A)+D(B)-D(A\cap B) .
\end{equation}
Here $D(A)\ge0$ by induction and $D(B)=0$. Up to a set of zero area, $A\cap B$ is empty or a finite union of bodies contained in $B$. Since $B$ is congruent to $C$, Lemma~\ref{lem:cheeger} gives $D(A\cap B)\le0$. Therefore $D(U)\ge0$, that is,
\[ \frac{P(U)}{\abs U}\le\lambda=\frac{P(C)}{\abs C} . \]
By Lemma~\ref{lem:boundary}, the same holds with boundary length as perimeter. A stadium with $L>0$ is not a disc, so this proves Theorem~\ref{main}.\qed

\begin{remark}
The last argument uses only that no subset of $C$ has a smaller perimeter-to-area ratio than $C$. So it applies to every compact convex set that is its own Cheeger set. In the plane, by \cite[Theorem~2]{KL}, these are the convex sets whose boundary curvature is at most $P(C)/\abs C$. The argument does not say whether other convex sets have the property.
\end{remark}

\section*{Provenance and verification}
August Norman directed the project, chose which question to pursue, and released this note. Anthropic's Claude (Opus 5.6) proposed the question, found the proof and wrote the text. A separate session of the same model tried to break the proof, found no gap, and pointed out the MathOverflow precedent, which is credited above. It also ran numerical experiments on unions of up to $29$ stadiums. None of them had a larger ratio than a single stadium, beyond rounding error. These experiments are not part of the proof; the scripts are at \url{https://github.com/purritolover/perimeter-area-overlapping-copies}.

A different AI model, \auditor{}, then audited the proof on 29 December 2026, in the version of commit \texttt{ca0e72e} of that repository. It found no substantive gap and suggested one clarification, the wording of the definition of $D$ in Section~\ref{sec:proof}, which was made afterwards.

The proof has not been formalized in a proof assistant.


\begin{thebibliography}{9}
\bibitem{Gyenes} Z. Gyenes, \emph{The ratio of the perimeter and the area of unions of copies of a fixed set}, Discrete Comput. Geom. \textbf{45} (2011), no.~3, 400--409. \href{https://doi.org/10.1007/s00454-010-9321-9}{doi:10.1007/s00454-010-9321-9}.
\bibitem{KL} B. Kawohl and T. Lachand-Robert, \emph{Characterization of Cheeger sets for convex subsets of the plane}, Pacific J. Math. \textbf{225} (2006), no.~1, 103--118. \href{https://doi.org/10.2140/pjm.2006.225.103}{doi:10.2140/pjm.2006.225.103}.
\bibitem{Keleti} T. Keleti, \emph{A covering property of some classes of sets in $\R^n$}, Acta Univ. Carolin. Math. Phys. \textbf{39} (1998), no.~1--2, 111--118.
\bibitem{KV} V. Kiss and Z. Vidny\'anszky, \emph{Unions of regular polygons with large perimeter-to-area ratio}, Discrete Comput. Geom. \textbf{53} (2015), no.~4, 878--889. \href{https://doi.org/10.1007/s00454-015-9688-8}{doi:10.1007/s00454-015-9688-8}. Question numbers refer to \href{https://arxiv.org/abs/1402.5452}{arXiv:1402.5452v2}.
\bibitem{Maggi} F. Maggi, \emph{Sets of finite perimeter and geometric variational problems}, Cambridge Stud. Adv. Math. \textbf{135}, Cambridge Univ. Press, 2012.
\bibitem{MO} user1688, answer to \emph{Perimeter/Area of finite union of unit squares $\le4$?}, MathOverflow, 13 March 2010. \url{https://mathoverflow.net/a/18045}.
\bibitem{Osserman} R. Osserman, \emph{Bonnesen-style isoperimetric inequalities}, Amer. Math. Monthly \textbf{86} (1979), no.~1, 1--29.
\bibitem{Santalo} L. A. Santal\'o, \emph{Integral geometry and geometric probability}, Addison-Wesley, 1976.
\end{thebibliography}
\end{document}